\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=2.75cm,right=2.75cm,top=2.7cm,bottom=2.7cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc}
\definecolor{linkblue}{RGB}{0,103,148}
\definecolor{accblue}{RGB}{40,95,125}
\definecolor{accamber}{RGB}{161,107,36}
\definecolor{paleblue}{RGB}{232,241,246}
\definecolor{paleamber}{RGB}{248,240,228}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Smoothability of nets of quadrics and reconstruction of point configurations},pdfauthor={Eren Ercan}}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\rk}{rank}

\begin{document}
\title[Smoothability of nets of quadrics]{Smoothability of nets of quadrics and reconstruction of point configurations}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{25 December 2026}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\cX}{\mathcal X}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\pf}{\operatorname{Pf}}
\newcommand{\orb}{\mathcal O}
\begin{abstract}
A local algebra of Hilbert function $(1,d,3)$ over an algebraically closed field of characteristic zero is smoothable for $4\le d\le11$ if and only if the skew matrix of its net of quadrics has rank at most $2d+2$. This removes the nonsingularity hypothesis in dimensions $9,10,11$ asked about by Erman and Velasco. The smoothable locus of nets is rational of dimension $\min(d^2+4d-12,d^2+3d-1)$ in every dimension $d\ge4$. At $d=12$ it is a prime divisor. For every $d\ge11$ a general smoothable net determines its configuration of $d+4$ points uniquely up to translation and common dilation. We recover the equations of the points from the degree $-1$ tangent space. Ordering them gives a Galois extension with group $S_{d+4}$. The Pfaffian locus itself is irreducible precisely through $d=12$. It is normal and Gorenstein in that range. At $d=13$ it is reduced with two components of equal dimension, one supported on nets with a common kernel. The key estimate keeps one extra column of a restricted commutator after eliminating a quadric of maximal rank.
\end{abstract}
\maketitle

\section{Two thresholds}
Write $V=k^d$ over an algebraically closed field of characteristic zero, $d\ge4$. For an ordered basis $Q_0,Q_1,Q_2$ of a net in $\Sym^2V^*$ set
\begin{equation}\label{eq:k}
 K(Q)=\begin{pmatrix}0&Q_0&-Q_1\\ -Q_0&0&Q_2\\ Q_1&-Q_2&0\end{pmatrix},
 \qquad p_d=\binom{d-2}{2}.
\end{equation}
Changes of basis act by congruence up to a nonzero factor, as follows from the volume form in three dimensions. In $\operatorname{Gr}(3,\Sym^2 V^*)$ let $\cX_d$ be the scheme defined by the size $2d+4$ Pfaffians. We work on ordered independent triples, a smooth frame bundle over the Grassmannian. The algebra of the net is $k\oplus V\oplus k^3$, with products of two vectors given by the three forms and with $k^3$ annihilating the maximal ideal. All local algebras of Hilbert function $(1,d,3)$ arise this way by lifting a basis modulo the square of the maximal ideal.

\begin{maintheorem}\label{th:smooth}
For $4\le d\le11$, the algebra of a net is smoothable if and only if
\[
                         \rk K(Q)\le 2d+2 .
\]
In particular the criterion applies when every quadric in the net is singular.
\end{maintheorem}

Cartwright, Erman, Velasco and Viray \cite{CEVV} proved the length-eight case. Erman and Velasco \cite[Theorems 1.2 and 1.4]{EV} proved necessity, sufficiency through $d=8$ and sufficiency through $d=11$ in the presence of a nonsingular quadric. They proved failure of sufficiency for every $d\ge12$. Theorem~\ref{th:smooth} answers their Remark~6.3. We use their theorem on the open set with a nonsingular quadric. Our argument proves density by bounding the dimension of the complement \emph{inside} the rank condition.

\begin{maintheorem}\label{th:geometry}
The scheme $\cX_d$ has the following properties.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$d$ & Components & Scheme structure\\
\midrule
$4$ through $12$ & One, codimension $p_d$ & Normal and Gorenstein\\
$13$ & Two, both of codimension $55$ & Reduced and Gorenstein\\
$\ge14$ & At least two & Dimension exceeds the expected one\\
\bottomrule
\end{tabular}
\end{center}
At $13$ the second component is the closure of the nets with a common kernel line whose quotient contains an invertible form and whose quotient skew matrix has rank at most $28$.
\end{maintheorem}

Theorem~\ref{th:dim} computes the dimension of the smoothable locus even when the rank condition ceases to characterize it. At $d=11$ the configuration map becomes generically finite modulo translation and common dilation. Section~\ref{sec:reconstruct} proves uniqueness for unordered configurations and gives equations by saturation in all higher dimensions. Lemma~\ref{lem:raise} propagates this property to every larger dimension and also applies to spaces of more than three quadrics.

The dimension drop at a singular net has two sources. A maximal-rank quadric restricts the polar spaces of the other two. The rank test still sees part of their commutator, together with a column from the kernel of the chosen quadric. We first give the estimate for this column.

\section{A restricted commutator with one extra column}
Work on a space of dimension $r$ with its standard nondegenerate symmetric form. Let $\cS_r$ be the symmetric matrices and $X$ a fixed $t$-plane. Put $Y=X^\perp$ and $y=r-t$. Restriction of an alternating matrix to $Y$ means restriction of the bilinear form, whether or not $Y$ is degenerate. Set $b(a)=\binom{\max(a,0)}2$.

\begin{lemma}\label{lem:column}
For varying $A,B\in\cS_r$, every fibre of $(A,B)\mapsto[A,B]|_Y$ has codimension at least $\binom y2$. For $u\ne0$ and any $v$ in $k^r$, every fibre of
\[
 (A,B)\longmapsto\bigl([A,B]|_Y,\ (Av-Bu)|_Y\bigr)
             \in\Alt(Y)\oplus Y^*
\]
has codimension at least $\binom y2+y-2$. Vectors in the second component are viewed as covectors under the ambient form.
\end{lemma}
\begin{proof}
Stratify $B$ by Jordan block data with $l$ distinct eigenvalues and let $a$ be the dimension of its skew centralizer. The stratum has codimension $r-l+a$ in $\cS_r$. Indeed each fixed Jordan form gives one orthogonal orbit. If two symmetric matrices are similar by $g$, then $g^tg$ commutes with the source, and a polynomial square root of $g^tg$ makes the similarity orthogonal after division. Such a square root exists by truncated Taylor series at each nonzero eigenvalue and the Chinese remainder theorem. The orbit has dimension $\binom r2-a$ and the eigenvalues add $l$ parameters. For fixed $B$ the linear map $A\mapsto[A,B]$ has cokernel of dimension $a$ by trace duality. After restriction the cokernel has dimension at most $a$. This proves the first assertion.

For the second assertion we may replace $Av-Bu$ by $-Bu$ and estimate the zero fibre. Here are the two dimension comparisons. For either map the polynomials are homogeneous of degrees two and one, so the cone at infinity of any nonempty fibre lies in the zero fibre. Equivalently one can scale both variables towards zero and take the closure of the resulting family. Within the zero fibre replace $Av-Bu$ by $\tau Av-Bu$. All fibres over $\tau\ne0$ are isomorphic by rescaling $A$. Each component of the family over the punctured line has closure meeting $\tau=0$, because the fibres are cones containing the origin. Its special fibre has dimension at least the dimension of a general fibre. Thus imposing $Bu\in X$ suffices.

On a fixed orbit, where $Bu$ is independent of $u$, the subgroup fixing $u$ moves $Bu$ in dimension $r-2$. In fact it is transitive on independent second vectors with the given two pairings with $u$ and themselves by Witt extension. The two equations have independent gradients at such a vector. Equivalently the differential sends a skew matrix killing $u$ to its value at $Bu$, with image $\langle u,Bu\rangle^\perp$, by extension of alternating forms. Hence $Bu\in X$ costs at least $r-2-t=y-2$ dimensions on that part of the orbit. On the dependent part let $h$ be the dimension of the relevant eigenspace. As $u$ varies on its orthogonal orbit of dimension $r-1$, the eigenvector condition costs at least $r-1-h$. Since $r-l\ge h-1$, the total cost there including $r-l$ is at least $r-2$. These estimates apply for each fixed set of eigenvalues. Adding the $\binom y2-a$ conditions on $A$ and the stratum codimension proves the result.
\end{proof}

\begin{lemma}\label{lem:main}
For $2j\ge2$ the locus $\rk[A,B]\le2j$ in $\cS_r^2$ is irreducible of codimension $b(r-2j)$. For $2j=2$ it is smooth outside a subset of codimension at least two in that locus.
\end{lemma}
\begin{proof}
The variety of alternating forms of rank at most $2j$ has codimension $p=b(r-2j)$, by choosing its radical and the induced form. Every component of its inverse image has codimension at most $p$ by intersecting with the graph. The preceding proof gives codimension at least $p+r-l$ on each stratum of $B$. Thus every component meets the simple-spectrum open set. There the map in $A$ is a surjection of vector bundles, and the inverse image is locally a product with an affine space, proving irreducibility.

For $2j=2$ and $a=0$ the map is smooth, and the rank-two locus of alternating forms is smooth. Rank zero has relative codimension at least two when $r\ge3$ (the smaller cases are immediate). When $a>0$, the image for fixed $B$ is a proper subspace, and rank-two forms span the whole alternating space. Intersecting the rank variety with that subspace costs at least one more dimension in the estimate $p+r-l$. Here $l<r$, as required.
\end{proof}

On the open set of nets containing a nonsingular quadric, choose it as $Q_0$ and normalize to $I_d$. Elimination gives $\rk K=2d+\rk[Q_1,Q_2]$. The normalized triples and changes of bases parametrize the open set. Normalization can be made étale locally, or one can pull back by the smooth bundle of orthonormal frames. Lemma~\ref{lem:main} gives irreducibility, codimension $p_d$ and regularity in codimension one on this open set.

\section{The singular nets}\label{sec:bound}
Let $r=d-c$ be the maximum rank in a net, with $c\ge1$. We may take $Q_0$ of this rank and write
\[
 Q_0=\begin{pmatrix}I_r&0\\0&0\end{pmatrix},\quad
 Q_1=\begin{pmatrix}A&U\\ U^t&0\end{pmatrix},\quad
 Q_2=\begin{pmatrix}B&V\\ V^t&0\end{pmatrix}.
\]
In this section $V$ in a matrix denotes an $r\times c$ block. Taking a general first member is an open choice in each frame fibre. The lower zero blocks follow from the linear term of the Schur complement of $Q_0+\lambda Q_1+\mu Q_2$. Its quadratic terms give
\begin{equation}\label{eq:gram}
 U^tU=V^tV=0,\qquad U^tV+V^tU=0 .
\end{equation}
Put $X=\operatorname{im}[U\ V]$, $t=\dim X$ and $Y=X^\perp$. Eliminate the $2r$ pivots of $Q_0$ in \eqref{eq:k}. The remaining two copies of $k^c$ in the first two blocks pair only with the last $k^r$ by $U,V$. They give $2t$ further pivots. Taking the orthogonal quotient leaves, up to overall sign, the alternating form
\begin{equation}\label{eq:res}
 R=\left.\begin{pmatrix}
 [A,B]&AV-BU\\
 -(AV-BU)^t&U^tV-V^tU
 \end{pmatrix}\right|_{Y\oplus k^c}.
\end{equation}
Indeed before the last elimination the two extra blocks are isotropic and their common orthogonal condition on the last $k^r$ is exactly membership in $Y$. Any unpaired dimensions in those two blocks contribute zero. Thus
\[
 \rk K=2r+2t+\rk R,\qquad
 t\le c+1,\qquad \rk R\le b_0=2c+2-2t
\]
on $\cX_d$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[fill=paleblue,draw=accblue](0,0)rectangle(2.2,1.8);
\node at (1.1,1.12){$Q_0$};
\node at (1.1,.61){$2r$ pivots};
\draw[->,thick,accblue](2.36,.9)--(3.18,.9);
\draw[fill=paleblue,draw=accblue](3.34,0)rectangle(5.75,1.8);
\node at (4.54,1.12){$[U\ V]$};
\node at (4.54,.61){$2t$ pivots};
\draw[->,thick,accblue](5.91,.9)--(6.74,.9);
\draw[fill=paleblue,draw=accblue](6.9,-.36)rectangle(9.55,2.29);
\node at (8.22,.97){$[A,B]|_Y$};
\draw[fill=paleamber,draw=accamber](9.55,-.36)rectangle(10.04,2.29);
\draw[fill=paleamber,draw=accamber](6.9,-.85)rectangle(9.55,-.36);
\draw[accamber](9.55,-.85)rectangle(10.04,-.36);
\draw[<-,accamber,thick](10.04,.96)--(10.63,.96);
\node[anchor=west,align=left] at (10.63,.96){one column\\of $AV-BU$};
\end{tikzpicture}
\caption{The two eliminations and the principal submatrix used for the estimate. The extra column increases the order from $y$ to $y+1$ without increasing the allowed rank.}\label{fig:one}
\end{figure}

\begin{proposition}\label{pr:bound}
For $0\le t\le\min(r,c+1)$ put $y=r-t$, $i=y-b_0$ and define
\[
 h=\begin{cases}t&t\le3\ \text{or}\ t=c+1,\\
                 \lceil t/2\rceil&\text{otherwise}.\end{cases}
\]
The stratum just described has codimension in the ambient space of nets at least
\begin{equation}\label{eq:bound}
 3\binom{c+1}2+(r-t)(2c-t)+\binom{h+1}2+
 \max\bigl\{b(i),\,b(i+\mathbf1_{t>0})-2\bigr\}.
\end{equation}
\end{proposition}
\begin{proof}
The corank of $Q_0$ and the two zero blocks cost the first term. The rank of $[U\ V]$ costs the second term. For the third, if $t\le3$ the Gram matrix of $[U\ V]$ has rank twice the rank of the alternating matrix $U^tV$, hence either zero or at least four. If $t=c+1$ then $R=0$, again forcing $U^tV=0$. In either case $X$ is totally isotropic. In the other cases one of $U,V$ has at least $h$ independent columns, mutually orthogonal by \eqref{eq:gram}. In a rank-$t$ matrix a specified list of $h$ independent columns ranges freely over frames with fibres of constant dimension by the general linear action. Isotropy of this frame costs $\binom{h+1}2$, since the Gram map on independent columns has surjective differential. There are finitely many choices of the list.

Fix $U,V$. The first block of \eqref{eq:res} must have rank at most $b_0$. Lemma~\ref{lem:column} gives the bound $b(i)$ by the dimension of the rank variety. If $t>0$, interchange the two forms if needed and take a nonzero column $u$ of $U$ and the corresponding column $v$ of $V$. The principal submatrix in Figure~\ref{fig:one} has the same rank bound and order $y+1$. Its ambient dimension is $\binom y2+y$. Applying the second part of the lemma gives $b(i+1)-2$.
\end{proof}

\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
$d$ & $c=1,t=0$ & $c=1,t>0$ & $c=2$ & $c\ge3$\\
\midrule
9 & 4&3&5&12\\
10 &3&3&4&9\\
11 &2&3&3&7\\
12 &1&3&2&5\\
13 &0&3&1&2\\
\bottomrule
\end{tabular}
\end{center}
The entries are minima of \eqref{eq:bound} minus $p_d$ over the indicated integer ranges, including empty geometric strata in the numerical bound. To reproduce them take $c=1,\ldots,d-1$, $t=0,\ldots,\min(d-c,c+1)$ and use $i=d-3c+t-2$. For $4\le d\le8$ the respective minima over all $c,t$ are $5,4,3,3,3$.

\begin{proof}[Proof of Theorem~\ref{th:smooth}]
Every component of $\cX_d$ has codimension at most $p_d$, by intersection of a linear subspace with the universal alternating rank variety. The table excludes any component consisting of singular nets through $d=12$. Lemma~\ref{lem:main} gives irreducibility. For $d\le11$, Erman and Velasco's criterion applies on the dense open set containing a nonsingular quadric. Smoothability is closed, which proves the assertion.
\end{proof}

\section{The component at thirteen and the scheme structure}
The exception $c=1,t=0$ is a common radical line. Its dimension can be computed without estimates. Choose the line, then take a net on the quotient of dimension $d-1$ with an invertible member. Its skew rank must be at most $2d+2$, so the normalized commutator has rank at most four. The common line is unique and Lemma~\ref{lem:main} gives an irreducible locus of codimension
\begin{equation}\label{eq:line}
  3d-(d-1)+b(d-5)=p_d+13-d\qquad(d\ge 9).
\end{equation}
At $d=13$ the closure is therefore a second component. It lies in the closed set of singular nets and cannot be a proper closed subset of equal dimension in the first component. The table excludes any further component. At $d>13$ the same locus has larger dimension than the component meeting the invertible open set, proving reducibility.

\begin{lemma}\label{lem:smoothline}
For $d=12,13$ a general member of the common-line stratum of \eqref{eq:line} is a smooth point of the Pfaffian scheme.
\end{lemma}
\begin{proof}
Set $r=d-1$, $U=V=0$ and let $[A,B]$ have rank four with kernel $Y_0$ of dimension $r-4$. The radical of $K$ consists, in the coordinates after the first elimination, of $Y_0$ and three copies of the common line. At a point of the prescribed rank, the normal space to the universal Pfaffian locus consists of the alternating forms on the radical, by skew elimination.

Take $B$ diagonal with distinct entries. Varying $A$ gives every alternating form on $Y_0$. Varying the three lower right entries of $Q_0,Q_1,Q_2$ gives all pairings among the three lines. Finally the off-diagonal variations $u,v$ of $U,V$ give, up to signs and order,
\[
                u|_{Y_0},\quad v|_{Y_0},\quad(Av-Bu)|_{Y_0}.
\]
Indeed the elimination giving \eqref{eq:res} before the $2t$ pivots has exactly these linear terms. The first two restrictions are arbitrary, and the third can be adjusted independently if no nonzero $x\in Y_0$ has both $Ax,Bx\in Y_0$.

Choose distinct positive integers $s_i$, let $B_{ii}=s_i^4$, and put $T_{ij}=s_i^{j-1}$ for $1\le j\le4$. Prescribe $[A,B]=TJT^t$ for an invertible alternating $J$ of order four. This determines the off-diagonal entries of a symmetric $A$. Put $A_{ii}=\lambda s_i^8$. Here $Y_0=\ker T^t$. The matrix $[T,\ BT,\ AT]$ has rank $r$ for general $\lambda$. Indeed divide the last four columns by $\lambda$ and let $\lambda$ tend to infinity. The limiting matrix is a Vandermonde matrix on powers $0,\ldots,11$ and $r\le12$. This proves the required intersection of kernels is zero. The differential surjects onto the normal space and the assertion follows.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:geometry}]
The generic Pfaffian ring is Gorenstein and Cohen--Macaulay \cite{GK}. Up to $d=13$ the linear equations defining the matrix space \eqref{eq:k} cut the expected dimension on independent triples, by the dimension calculation. In local rings there they form a regular sequence. Hence the resulting scheme is Gorenstein and Cohen--Macaulay. It is generically smooth on every component by the two lemmas on commutators and the common line, so it is reduced. Through $d=11$ the singular-net complement of the invertible open set has codimension at least two. At $12$ its only possible divisor has a smooth general point by Lemma~\ref{lem:smoothline}. Together with Lemma~\ref{lem:main} this proves regularity in codimension one, hence normality by Serre's criterion. These properties descend along the smooth frame bundle.
\end{proof}

\section{The dimension of the smoothable locus in every rank}
Write $\cS_{d,e}$ for the locus of smoothable ideals of Hilbert function $(1,d,e)$ supported at the origin, in the Grassmannian of $e$-planes of quadrics. We use $\cS_{d,e}$ with two subscripts to distinguish it from the vector space $\cS_r$ of symmetric matrices.

\begin{theorem}\label{th:dim}
For all $d\ge4$ the smoothable locus of nets is irreducible of dimension
\[
        \dim\cS_{d,3}=\min\{d^2+4d-12,\ d^2+3d-1\}.
\]
For $d\ge12$ its codimension in the component of $\cX_d$ meeting the invertible open set is $d-11$. In particular $\cS_{12,3}$ is a prime divisor on the normal variety $\cX_{12}$. For $d\ge11$ a general smoothable net comes from finitely many configurations of $d+4$ points modulo translation and common dilation.
\end{theorem}

The configuration map of Erman and Velasco \cite[Propositions 3.1 and 3.2]{EV} gives $\cS_{d,e}$ as the closure of the image of configurations of $d+e+1$ distinct points under passage to the homogeneous ideal of leading forms. Indeed the map on the smoothable component is regular where the Hilbert function has the indicated first two steps, and the distinct points are dense there. Normalize an affine frame to $0,e_1,\ldots,e_d$ and call the remaining columns $v_1,\ldots,v_e$. Restoring the linear frame $G\in\mathrm{GL}_d$, the map is
\begin{equation}\label{eq:config}
        (G,(v_j))\longmapsto
       \left\langle GQ(v_j)G^t:1\le j\le e\right\rangle,
       \qquad Q(v)=vv^t-\operatorname{diag}(v).
\end{equation}
These forms are the quadratic evaluations at each extra point minus the affine interpolation from the frame. This proves irreducibility and the upper bound $d^2+ed-1$ since scalar changes of $G$ have no effect.

\begin{lemma}\label{lem:raise}
For $e\ge3$, if $\dim\cS_{d,e}=d^2+ed-1$, then $\dim\cS_{d+1,e}=(d+1)^2+e(d+1)-1$.
\end{lemma}
\begin{proof}
In characteristic zero the hypothesis gives a general tuple at which the kernel of the differential consists of common dilation. Work at the identity frame and choose $Q(v_3)$ invertible and $v_1\ne v_2$. Write $Q_j=Q(v_j)$. With an auxiliary change of basis $R$ of the net, the differential equations are
\begin{equation}\label{eq:linear}
   LQ_j+Q_jL^t+w_jv_j^t+v_jw_j^t-\operatorname{diag}(w_j)
                         =\sum_i R_{ji}Q_i .
\end{equation}
Here $L$ varies the frame and $w_j$ varies the point. The coefficients $R_{ji}$ are unique. In dimension $d+1$ append $\tau s_j$ to each $v_j$, with $s_1=s_2=1$ and the others zero. At $\tau=0$ the equations on the original block are unchanged. The last diagonal equations force the last entries of the variations of the points to vanish. The off-diagonal equations force the first $d$ entries of the last row of the frame variation to vanish by invertibility of $Q_3$.

If a second kernel direction existed over $k((\tau))$, subtract a scalar solution to set $L_{11}=0$ and take its first nonzero coefficient by rescaling. At order zero only the last column $(u,t)$ of the frame variation remains, and it must be nonzero. Let $m^t$ be the first-order variation of the bottom left row, and $y_j$ the first-order variation of the last coordinate of $w_j$. At order one the bottom right and off-diagonal blocks of \eqref{eq:linear} give respectively
\[
            y_j=-2t s_j,\qquad Q_jm=s_j(u+t v_j).
\]
Indeed the new form has cross column $\tau s_jv_j$ and last diagonal entry $-\tau s_j+O(\tau^2)$, while the old change of basis is zero at order zero. The third equation gives $m=0$, and the first two now give $u=t=0$. This contradiction proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:dim}]
Theorem~\ref{th:smooth} and the codimension of $\cX_d$ give the first expression through $11$. At $11$ both expressions equal $153$. Apply Lemma~\ref{lem:raise} successively. A general configuration has an invertible quadric, so its closure lies in the component of dimension $d^2+4d-12$. The fibre assertion follows from equality with the dimension of the configuration space after fixing translation and one scalar. Excluding a proper invariant closed subset of the configurations cannot remove a component dominating the image in that range, by the same dimension count.
\end{proof}

\begin{corollary}\label{cor:more}
The dimension $d^2+ed-1$ also holds for $e=4$ and $d\ge5$, for $e=5$ and $d\ge7$, for $e=6$ and $d\ge5$, and for $7\le e\le10$ and $d\ge6$.
\end{corollary}
\begin{proof}
It suffices to check the first $d$ in each range. The following ranks of the coefficient matrix of \eqref{eq:linear}, after subtracting the $e^2$ independent columns for $R$, attain the dimension bound:
\[
\begin{array}{c|rrrrrrr}
 e&4&5&6&7&8&9&10\\
 d&5&7&5&6&6&6&6\\
 \rk-e^2&44&83&54&77&83&89&95
\end{array}
\]
The ancillary file \texttt{verification/nets/check.py} gives the points and computes the ranks modulo $1000003$. Each rank is a lower bound over $\Q$. Apply Lemma~\ref{lem:raise}. The same file evaluates the integer bounds in Section~\ref{sec:bound}, checks the normal derivatives for the common line, and independently checks the configuration ranks for nets through $d=16$.
\end{proof}

\section{Reconstruction from a general smoothable net}\label{sec:reconstruct}
We strengthen finiteness to uniqueness. Here configurations are unordered, and the coordinates of the net are fixed.

\begin{theorem}\label{th:recover}
For every $d\ge11$ a general smoothable net determines the configuration of $d+4$ points uniquely up to translation and common dilation. After those choices both the linear and constant terms of its quadratic equations are recovered by linear systems. For every $d\ge12$ the dimension of the degree $-1$ tangent space is $d+1$ on a general smoothable net and $d$ on a general net of the component of $\cX_d$ containing an invertible quadric.
\end{theorem}

Let $E$ denote the space of linear polynomials. Write $I_2\subset\Sym^2 E$ for the common kernel of the three functionals $Q_j$, now indexed by $1,2,3$. Let $\mathcal T$ be the solution space of
\begin{equation}\label{eq:cubics}
 M:I_2\to E,\quad C_j\in(\Sym^3 E)^*,\qquad
 C_j(qv)=Q_j(M(q),v)\quad(q\in I_2,\ v\in E).
\end{equation}
These are precisely the degree $-1$ homomorphisms from the homogeneous ideal to its quotient. In degrees two and three the maps are $M$ and $(C_j)$, and all higher degrees map to zero. The multiplication conditions are exactly \eqref{eq:cubics}. The $d$ translations give independent solutions: contraction by a nonzero covector maps $\Sym^2 E$ onto $E$, so on $I_2$ its rank is at least $d-3$.

The equations on the points of a configuration have the form $q=M(q)+c(q)$ for $q\in I_2$. Taking leading coefficients in the degree filtration gives \eqref{eq:cubics} with $C_j$ obtained by reducing cubics on the points modulo affine functions. This solution is independent of translations. Otherwise a translation makes $M=0$. All differences of the squares of the translated points would then lie in the net. The squares would span a space of dimension at most four, impossible since the points span and the squares of $d$ independent vectors are independent. Thus
\[
                       \dim\mathcal T\ge d+1
\]
on all smoothable nets by closedness of the rank condition.

\begin{lemma}\label{lem:inductT}
The general dimensions of $\mathcal T$ are $d+1$ on $\cS_{d,3}$ for $d\ge11$ and $d$ on the component meeting the invertible open set of $\cX_d$ for $d\ge12$. On both general loci $I_2 E=\Sym^3 E$.
\end{lemma}
\begin{proof}
For the base cases the following computations give upper bounds in characteristic zero. The ranks are taken after eliminating $M$ by $Q_1^{-1}$ in \eqref{eq:cubics}.
\[
\begin{array}{lrrr}
 &d&\dim I_2 E&\text{nullity over }\mathbb F_{1000003}\\
 \text{configuration}&11&286&12\\
 \text{rank-two commutator}&12&364&12
\end{array}
\]
The script \texttt{tangent.py} in the directory \texttt{verification/nets} constructs these matrices and computes the ranks. In the second example $Q_1=I$, $Q_2$ is diagonal with entries $1,\ldots,d$ and $Q_3$ is symmetric with prescribed rank-two commutator. Both examples lift to characteristic zero by the same formulas, the first by \eqref{eq:config}. Nonzero minors persist, and translations and the configuration solution give the lower bounds.

For the induction take a general triple in the appropriate locus, with all $Q_j$ invertible, $Q_2^{-1}Q_3$ of simple spectrum and $Q_3Q_2^{-1}Q_1$ nonsymmetric. These are open conditions. The last follows from skew rank $2d+2$, which holds in the base examples and persists at the extensions below. For simple spectrum on configurations one can take $v_2,v_3$ small scalar multiples of vectors with distinct coordinate ratios and use the diagonal leading terms of \eqref{eq:config}. On the commutator locus even diagonal triples give the spectrum condition. One consequence we shall use is
\begin{equation}\label{eq:scalar}
 Q_2T,\ Q_3T\in\langle Q_1,Q_2,Q_3\rangle\quad\Longrightarrow\quad T\text{ scalar}.
\end{equation}
Indeed write $Q_2T$ in the indicated basis. Symmetry of $Q_3T$ kills the coefficient of $Q_1$. Moreover $Q_3Q_2^{-1}Q_3$ cannot be in the span: after multiplication on the left by $Q_3Q_2^{-1}$, symmetry would again eliminate $Q_1$, leaving a quadratic relation on a matrix of simple spectrum.

Add a coordinate $z$ and take the special triple $Q_1\oplus1,Q_2\oplus0,Q_3\oplus0$. Choose $q_j$ with $Q_i(q_j)=\delta_{ij}$. The relations are
\[
                       I_2,\qquad zv\ (v\in E),\qquad z^2-q_1 .
\]
Their products by linear forms span all cubics, using the old assertion and $z^3=z(z^2-q_1)+zq_1$. Write a solution as
\[
 M(q)=M_0(q)+\alpha(q)z,\quad
 M(zv)=Tv+l(v)z,\quad M(z^2-q_1)=p+cz.
\]
Restriction gives an old solution $M_0$. Evaluating $C_j(zuv)$ in the two orders gives symmetry of $Q_jT$. Evaluating on $zI_2$ then gives \eqref{eq:scalar}, so $T$ is scalar and $\alpha=0$. Write $C_j^0$ for the old cubic functionals. Computing $C_j(z^2v)$ in two ways gives
\[
        \delta_{j1}l(v)=Q_j(p,v)+C_j^0(q_1v).
\]
Thus $p,l$ are determined by the old solution. Translation in $z$ accounts for the scalar in $T$. The only possible extra direction is $c$, represented by $M(z^2-q_1)=z$ with all other values zero.

We remove that direction in both families. Keep $Q_1\oplus1,Q_3\oplus0$ and replace the second form by
\[
               \begin{pmatrix}Q_2&\tau u\\ \tau u^t& O(\tau^2)\end{pmatrix},
                  \qquad u\ne0 .
\]
For configurations split the first extra point into $(v_1,1),(v_1,-1)$, move the second to $(v_2,\tau)$ and leave all other points at height zero. Subtracting half the difference of the split evaluations times $\tau$ in the second affine relation gives this triple with $u=v_2$ and last entry $\tau^2$. For the commutator locus use last entry zero and choose $u$ with $Q_3Q_1^{-1}u$ a nonzero vector in the image of $Q_2Q_1^{-1}Q_3-Q_3Q_1^{-1}Q_2$. The bordered commutator still has rank two, since its new column lies in its old image.

If the general kernel were larger than claimed, the extra $c$ direction would lift to first order. Indeed the special kernel has dimension at most one above the claimed dimension. Equality of the generic and special dimensions makes the kernel a direct summand over $k[[\tau]]$ by a unit minor. Normalize the special extra direction to $c=1$ with the other values zero. To first order the relations become
\[
              I_2,\qquad zv-\tau u(v)q_2,\qquad z^2-q_1 .
\]
At order one the old block is an old solution. Subtract $\tau$ times translations and, for configurations, the family of configuration solutions to make that block zero. These solutions are regular near zero since the evaluation ranks are constant. Denote first variations by dots. For $j=2,3$, applying \eqref{eq:cubics} to the middle relation times $z$ gives $\dot C_j(z^2v)=0$ since the special $C_j$ vanishes for these $j$. The last relation times $v$ now gives
\[
             Q_3(\dot p,v)=0,\qquad Q_2(\dot p,v)+u(v)=0 .
\]
Invertibility of $Q_3$ contradicts $u\ne0$. This proves the induction by semicontinuity and irreducibility.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:recover}]
The remaining line modulo translations determines $M$ up to the allowed choices. For every linear syzygy $\sum_i q_i v_i=0$, set $H=\sum_i M(q_i)v_i$. By \eqref{eq:cubics}, $H\in I_2$. Evaluating the syzygy on the configuration and taking affine parts gives
\[
                     M(H)+\sum_i c(q_i)v_i=0.
\]
The homogeneous system for $c$ has zero kernel. Otherwise a nonzero solution $c_0$ gives the $d$ maps $q\mapsto c_0(q)v$, $v\in E$, all satisfying \eqref{eq:cubics} because they respect every linear syzygy modulo $I_2$. They are independent of translations by the rank bound $d-3>1$. This contradicts Lemma~\ref{lem:inductT}. Hence the constants are unique. The reconstructed quadrics generate the ideal: their leading forms already generate $I_2$ and every cubic, so their affine quotient has dimension at most $d+4$, attained on the points.
\end{proof}

\begin{corollary}\label{cor:saturate}
For $d\ge11$, equations for the whole reduced smoothable locus can be obtained on Grassmannian charts by saturation using only the net and linear systems.
\end{corollary}
\begin{proof}
On charts where the cubic multiplication map of Lemma~\ref{lem:inductT} is onto require the rank drop $\dim\mathcal T\ge d+1$ by minors, keeping a pivot minor so equality holds. Choose a complement to translations and normalize one coordinate of the extra line. Solve for the constants using a full column minor and impose all remaining consistency equations. In the proposed quotient use the basis $1,E,q_1,q_2,q_3$ of size $d+4$. Products of linears reduce by the reconstructed quadrics. To reduce cubics, fix a right inverse to the surjection $I_2\otimes E\to\Sym^3 E$ and substitute the affine equations. This constructs all coordinate multiplication matrices. Require them to commute and require each reconstructed equation to vanish on them. The vector $1$ is cyclic since the three $q_j$ are obtained by multiplying linear forms. Thus the quotient has the prescribed dimension, using the leading-form bound for the reverse inequality. Invert the determinant of the trace pairing, which is equivalent to reducedness in characteristic zero. These conditions give a configuration with the original net of leading forms. They hold for a general smoothable net by Theorem~\ref{th:recover}. Clear denominators, saturate by the product of the chosen pivots and the trace determinant and take the radical. Taking the union of the resulting closures gives exactly $\cS_{d,3}$ by irreducibility. This procedure need not give minimal generators.
\end{proof}
\section{Rationality and monodromy}
\begin{theorem}\label{th:rat}
The smoothable locus $\cS_{d,3}$ and the component of $\cX_d$ meeting the invertible open set are rational for every $d\ge4$. Both components at $d=13$ are rational. For $d\ge11$ the map from ordered configurations modulo translation and common dilation to $\cS_{d,3}$ induces a Galois extension of function fields with group $S_{d+4}$.
\end{theorem}
\begin{proof}
We give coordinates on the component of the rank locus for which some quadric is invertible. The same calculation works with any positive even commutator bound. Take the Grassmannian chart in which the first three diagonal entries give coordinates on the net, and use the unique basis $Q_0,Q_1,Q_2$ whose matrix of these entries is a fixed invertible matrix. Choose its columns as the first three entries of the diagonal matrices $I,\operatorname{diag}(1,\ldots,d),\operatorname{diag}(1^2,\ldots,d^2)$. Let $Q_0,Q_1$ vary freely with the stated entries, keeping $Q_0$ invertible. The affine-linear map on the remaining entries of $Q_2$,
\[
       Q_2\longmapsto Q_1Q_0^{-1}Q_2-Q_2Q_0^{-1}Q_1 ,
\]
surjects onto alternating matrices for a general pair. For the displayed diagonal pair each off-diagonal entry is simply multiplied by a nonzero difference. Retain this pivot minor, and solve for the off-diagonal entries. The chart is birational to an affine space times the variety of alternating matrices of bounded rank. The latter is rational by choosing the radical of a general form in a Grassmannian chart and a nondegenerate form on the quotient. This proves rationality on the first component. The common-line component at $13$ is birational over the projective space of lines to the same construction with bound four on the quotient, using a frame on an open set of that projective space.

For $d\le11$ apply Theorem~\ref{th:smooth}. For $d\ge11$ put $m=d+4$ and take $m$ points with distinct first coordinates. The unordered set is described by the monic polynomial of these coordinates and $d-1$ interpolating polynomials of degree less than $m$ for the other coordinates. Translate the first coordinate to make the sum of its values zero. Translate each other coordinate to kill the constant term of its polynomial. A common dilation by $a$ sends an interpolant $p(t)$ to $ap(t/a)$. Set the quadratic coefficient of the first interpolant to one by the unique such dilation on the open set where this coefficient is nonzero. The remaining coefficients are independent parameters. Theorem~\ref{th:recover} makes the resulting dominant rational map generically one-to-one, hence birational in characteristic zero. Ordering the roots gives the asserted extension, since the symmetric group acts faithfully on ordered configurations after this normalization and the fixed field is that of the unordered set.
\end{proof}

\section{The two-label test}
The rank has a direct interpretation in the alternating quotient of a finite algebra. Put $n=d+4$ and let $\mathcal G(A)$ be the quotient of $A^{\otimes n}$ by the radical of the pairing $(a,b)\mapsto\bigwedge_i a_ib_i$. Write $\omega=A^\vee$ and $m_\lambda=[\mathcal G(A):S^\lambda]$.

\begin{corollary}\label{cor:two}
If the net has zero common radical, then
\[
 m_{(n-2,2)}-\dim S^{(n-2,2)}
   = n-\dim\Sym_A^2\omega = \rk K-2d-2 .
\]
Consequently for $4\le d\le11$ and zero common radical, smoothability is equivalent to $\dim\Sym_A^2\omega\ge n$.
\end{corollary}
\begin{proof}
The two-label calculation in \cite{Eight} gives the first equality. For clarity, the tensors removed from $A\otimes A$ are precisely the symmetric tensors $w$ satisfying $(a\otimes1)w=(1\otimes a)w$ for all $a$. Their space is dual to $\Sym^2_A\omega$. Put $W=k^3$. Balancing against $W$ removes every term involving the unit since $\dim W>1$. Balancing against the degree-one space $V$ puts any $\Sym^2 V$ part in the common radical, hence it is zero. The $\Sym^2W$ part is free. For the cross term $\sum_i (v_i\otimes e_i+e_i\otimes v_i)$ balancing says $Q_i v_j=Q_j v_i$ for each pair of indices. This is the kernel of \eqref{eq:k} up to a permutation and signs. Thus the removed dimension is $6+3d-\rk K$. Apply Theorem~\ref{th:smooth}.
\end{proof}

\begin{question}
What is the divisor class of $\cS_{12,3}$ on $\cX_{12}$, and which equations generate its ideal without saturation?
\end{question}

\end{document}